\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={The last letter of 123-avoiding Jacobi permutations},
pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\NN}{\mathbb N}
\newcommand{\JJ}{\mathcal J}

\title{\color{ink}\bfseries The last letter of 123-avoiding\\Jacobi permutations}
\author{Daniel Cahill\\Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Problem 9.1 of Henke, Hoffman, Stephens, Yuan and Zhuang asks for
the last-letter distribution on 123-avoiding Jacobi permutations.
We give an exact all-size formula and a positive recurrence.
The existing correspondence with Dyck paths is refined by reversing
the path and reading its preorder tree-degree word. The degree at
position $j$ is positive precisely when $j$ is a left-to-right
minimum value of the permutation. A unary root corresponds to last
letter $1$; otherwise the last letter is the position of the first
leaf of an ordered tree whose positive degrees are odd. This gives
the distribution in terms of a single algebraic series. All
coefficients of the distribution, the bijections and the positive
recurrences are verified in Lean 4.
\end{abstract}

\section{Statement of the result}
Write $[n]=\{1,\ldots,n\}$. For a permutation $\pi$ of $[n]$
and a letter $\pi_i$, let $\rho(\pi_i)$ be the maximal consecutive
string of letters greater than $\pi_i$ immediately to its right.
A Jacobi permutation is one for which all these strings have even
length, including length zero. Let $\JJ_n(123)$ be the Jacobi
permutations with no increasing three-term subsequence, and put
\[
  L(n,k)=\#\{\pi\in\JJ_n(123):\pi_n=k\}
       \qquad(n\ge1,\ k\ge0).
\]
Problem 9.1 of \cite{hhsyz} asks to determine this distribution.
The unrefined enumeration is established in their Section 6;
the problem here is the last-letter refinement, not the
unrestricted Jacobi-permutation distribution studied in
\cite{lwy}.

Let $T(z)$ and $E(z)$ be the unique formal power series over
$\NN$ satisfying
\begin{equation}\label{eq:series}
 T=z(1+TE),\qquad E=1+T^2E,\qquad T(0)=0.
\end{equation}
They count respectively ordered rooted trees with every positive
outdegree odd, by number of vertices, and ordered forests of
an even number of such trees, including the empty forest.
In particular $E=(1-T^2)^{-1}$ and $T=z(1+T/(1-T^2))$.

\begin{theorem}\label{thm:main}
For every $n\ge1$,
\begin{equation}\label{eq:main}
 L(n,k)=
 \begin{cases}
 [z^n]T(z), & k=1,\\[2pt]
 [z^{n+1-k}]\dfrac{T(z)^2}{(1-T(z)^2)^{k-1}},
           & 2\le k\le n,\\[5pt]
 0, & k=0\text{ or }k>n .
 \end{cases}
\end{equation}
Equivalently the bivariate ordinary generating function is
\begin{equation}\label{eq:biv}
 \sum_{n\ge1}\sum_{k\ge1}L(n,k)z^n u^k
     =uT(z)+\frac{u^2zT(z)^2}{1-T(z)^2-uz}.
\end{equation}
\end{theorem}

The series equations characterize $T,E$ recursively: the
coefficient of $T$ at degree $m+1$ uses only earlier coefficients
of $T,E$; the coefficient of $E$ at degree $m+1$ uses only
coefficients of $T$ through degree $m$, since $T(0)=0$.
This also gives formal uniqueness, without analytic convergence.

\section{The Dyck-run correspondence}
We give the original minima correspondence explicitly, to establish
the precise statistic and the domain of the new refinement.
In a 123-avoiding permutation, the left-to-right minima have
positions $i_1=1<i_2<\cdots<i_s$ and values
$v_1>v_2>\cdots>v_s=1$. The nonminimum letters also form a
decreasing subsequence: two increasing nonminima would make
a 123 together with an earlier smaller letter.

Set $v_0=n+1$ and $i_{s+1}=n+1$. The $j$th block consists of
$v_j$ followed by its $i_{j+1}-i_j-1$ nonminima.
Define
\[
 a_j=v_{j-1}-v_j,\qquad b_j=i_{j+1}-i_j,\qquad
 A_j=\sum_{\ell=1}^j a_\ell,\quad B_j=\sum_{\ell=1}^j b_\ell .
\]
The word
\begin{equation}\label{eq:dyck}
 \chi(\pi)=U^{a_1}D^{b_1}\cdots U^{a_s}D^{b_s}
\end{equation}
is a Dyck path of semilength $n$. Indeed the first $B_j$
letters of $\pi$ are all at least $v_j$, so $B_j\le A_j$.
Both totals are $n$, each run has positive length, and the
inequality at the end of each down-run guarantees all prefix
heights are nonnegative.

Conversely, from these run lengths in any Dyck path define the
minimum values and positions by $v_j=n+1-A_j$ and
$i_j=1+B_{j-1}$. Place these minima and insert the remaining
labels in decreasing order into the remaining slots. Exactly
$A_j-j$ nonminimum labels exceed $v_j$, while the number of
nonminimum slots through block $j$ is $B_j-j$. The Dyck
inequality guarantees that the followers in block $j$ exceed
$v_j$. Thus the designated minima are exactly the actual
minima. The permutation is a shuffle of two decreasing
subsequences and avoids 123. This is the inverse of \eqref{eq:dyck}.

The greater run to the right of a minimum $v_j$ is its whole
block of followers, of length $b_j-1$. The next letter after
a nonminimum, if any, is smaller: subsequent nonminima
decrease, and every subsequent minimum is smaller than the
current block minimum. Thus its greater run is empty.
Consequently the Jacobi condition is exactly that all $b_j$
are odd. This recovers the correspondence in Section 6 of
\cite{hhsyz} (arXiv version, Eq. (6.1), Proposition 6.2
and Theorem 6.1).

\section{The last letter is a first-leaf statistic}
\begin{lemma}\label{lem:code}
There is a bijection from $\JJ_n(123)$ to preorder degree words
$(d_1,\ldots,d_{n+1})$ of ordered rooted trees with
$n+1$ vertices and all positive outdegrees odd. Under this
bijection,
\[
 d_x>0 \quad\Longleftrightarrow\quad
 x\text{ is a left-to-right minimum value of }\pi
 \qquad (1\le x\le n).
\]
Moreover $d_1=1$ if and only if $\pi_n=1$. If $d_1\ge3$,
then $\pi_n$ is the position of the first zero degree.
\end{lemma}
\begin{proof}
Reverse \eqref{eq:dyck} and exchange up- and down-steps.
The result is again a Dyck path; its up-runs have odd length.
Write this reversed path as $U^{b_s}D^{a_s}\cdots
U^{b_1}D^{a_1}$. For each of its $n$ down-steps, record the
number of up-steps immediately before it, and then append one
final zero. In terms of the run pairs the degree word is
\[
 \bigl(b_s,\underbrace{0,\ldots,0}_{a_s-1},
       b_{s-1},\underbrace{0,\ldots,0}_{a_{s-1}-1},
       \ldots,b_1,\underbrace{0,\ldots,0}_{a_1-1},0\bigr).
\]
The degree sum is $n$, all positive degrees are odd, and
\[
 1+\sum_{i=1}^{t}(d_i-1)>0\quad (0\le t<n+1),
 \qquad 1+\sum_{i=1}^{n+1}(d_i-1)=0.
\]
The first set of inequalities is the nonnegative height
condition of the reversed path, with one extra pending vertex.
To reconstruct an ordered tree, start with an ordered list of
one pending root slot. At each step fill the first pending
slot with a vertex and put its $d_i$ ordered child slots ahead
of the remaining slots. The inequalities guarantee that this
can be done up to the final slot, with none left over.
This produces exactly the preorder traversal of a unique
ordered rooted tree. Removing the appended zero, grouping
each positive degree with the immediately following zeros,
and reversing the run transformation recovers the original
Dyck path. Thus each stage is invertible.

The positive degree $b_j$ occurs at index
\[
 1+\sum_{\ell=j+1}^{s}a_\ell=v_j .
\]
The stated positive-degree characterization follows.
The root degree is $b_s$. When $b_s=1$, the final block is a
singleton with value $v_s=1$. When $b_s\ge3$, the final
letter is a nonminimum, necessarily the smallest nonminimum
because all nonminima decrease. By the characterization,
this smallest missing minimum value is the first zero
degree. All letters are in $[n]$, so it occurs before the
appended zero at index $n+1$.
\end{proof}

After a preorder root, the initial succession of positive
degrees follows the first child at every internal vertex,
until it reaches a leaf. Therefore the position of the first
zero equals the number of vertices on the leftmost chain
from the root to its first leaf, counted inclusively.
This is the new refinement of the earlier path correspondence.

\section{Enumeration by the leftmost chain}
The root of an admissible tree is a leaf or has a positive
odd number of ordered child trees. The root decomposition
therefore gives $T=z(1+T/(1-T^2))$, while ordered forests
of even length yield $E=1+T^2+T^4+\cdots$.
These are exactly \eqref{eq:series}.

By Lemma \ref{lem:code}, last letter $1$ corresponds to a root
of degree one, so the tree consists of a root and a single
admissible child tree. Its generating function by vertices
is $zT(z)$. A permutation of length $n$ has $n+1$ tree
vertices, giving $L(n,1)=[z^n]T(z)$.

Now fix $k\ge2$ and require a leftmost chain of exactly $k$
vertices, with leaf last. The root must have an odd
outdegree at least three, and its side trees after the first
child form an ordered forest of even positive length, hence
of at least two trees. This forest contributes
$T^2E$. Each of the remaining $k-2$ internal vertices of
the chain has an odd positive outdegree, and its side forest
has arbitrary even length, contributing $E$. The $k$
vertices of the chain contribute $z^k$. All side trees
are freely and independently chosen; conversely attaching
them at their designated vertices reconstructs exactly the
tree. Thus the series by tree vertices is
\[
       z^k(T^2E)E^{k-2}=z^kT^2E^{k-1}.
\]
After shifting from $n+1$ vertices to permutation length $n$,
the series by permutation length is
$z^{k-1}T^2E^{k-1}$. This proves \eqref{eq:main}. Summing
the geometric series in $k$ gives \eqref{eq:biv}.

As a check, putting $u=1$ in \eqref{eq:biv} gives
$T/z-1$. Indeed the full unrefined count is $[z^{n+1}]T$
by Lemma \ref{lem:code}. The first distributions are:
\begin{center}
\begin{tabular}{c|rrrrrrrr}
$n$ & $k=1$ & 2 & 3 & 4 & 5 & 6 & 7 & 8\\\hline
1 &1\\
2 &1&0\\
3 &1&1&0\\
4 &2&2&1&0\\
5 &5&4&2&1&0\\
6 &12&10&5&2&1&0\\
7 &30&26&14&6&2&1&0\\
8 &79&68&38&18&7&2&1&0
\end{tabular}
\end{center}
Entries omitted beyond the end of a row have $k>n$ and
are zero. In the attached independent diagnostic, direct
evaluation of the original permutation definition through
$n=8$ agrees entrywise with the side-forest recurrence.
The proof of the theorem does not depend on these tests.

\section{Positive recurrence}
A direct dynamic program avoids subtraction and rational
series operations. Let $F(m,h)$ count length-$m$ degree
strings that consume exactly $h$ pending ordered tree slots,
with nonnegative odd-or-zero degrees, never having no slots
before a vertex is consumed. In particular $F(m,h)$ counts
ordered forests of $h$ trees of total size $m$.
Let $G(m,h,k)$ count the same strings in which the first
zero degree occurs at position $k$.
With $F(0,h)={\bf1}_{h=0}$ and $G(0,h,k)=0$, for $m\ge0$,
\[
 F(m+1,h)=
 \begin{cases}
 0,&h=0,\\
 \displaystyle\sum_{\substack{0\le d\le m\\d=0\ {\rm or}\ d\ {\rm odd}}}
 F(m,h+d-1),&h>0 .
 \end{cases}
\]
For $G$, putting a zero degree first ends the initial chain,
and putting a positive odd degree first continues it:
\[
 G(m+1,h,k)=
 \begin{cases}
 0,&h=0\text{ or }k=0,\\
 F(m,h-1),&h>0,\ k=1,\\
 \displaystyle\sum_{\substack{1\le d\le m\\d\ {\rm odd}}}
       G(m,h+d-1,k-1),&h>0,\ k\ge2 .
 \end{cases}
\]
The degree bounds $d\le m$ are necessary: after consuming
a root degree $d$ from $h\ge1$ slots, the remaining $m$
vertices must consume $h+d-1$ slots, so $h+d-1\le m$.
The formulas for all $n\ge1,k\ge0$ are
\begin{equation}\label{eq:dp}
 L(n,k)=
 \begin{cases}
 F(n,1),&k=1,\\
 \displaystyle \sum_{\substack{3\le d\le n\\d\ {\rm odd}}}
        G(n,d,k-1),&k\ge2,\\
 0,&k=0.
 \end{cases}
\end{equation}
The zero convention for out-of-range $k$ also follows from
the degree-word bijection. States with $h>m$ or $k>m$ vanish.
Memoizing all surviving states for inputs up to length $n$
uses $O(n^3)$ integer cells and $O(n^4)$ additions.
Each word of length $m\le n+1$ has every degree at most $m$,
so the integers being counted have $O(n\log(n+1))$ bits.
These bounds are ordinary algorithmic estimates, not formal
complexity theorems.

\newpage
\section{Formal verification and reproduction}
\noindent\textbf{Machine-checked statements.}
The accompanying Lean 4 project represents the original
permutation as a list permuting $[n]$, 123 avoidance as
the absence of an increasing length-three sublist, and the
Jacobi condition as even length of the actual take-while
greater run at each list position. The literal audit
theorems \texttt{JacobiAudit.exact\_recurrence} and
\texttt{JacobiAudit.exact\_series} assert the actual cardinality
of that subtype, for every natural $k$ and $n>0$.
\texttt{Jacobi.refinedEquiv} gives the full exact bijection,
with both minima-block and degree-word inverses.

The tree representation is the preorder pending-slot code,
with unique first-tree splitting and ordered forest convolution.
The project verifies the two power-series identities in
\eqref{eq:series} in Mathlib's natural-coefficient power
series, the entire family
$L_k(z)=z^{k-1}T^2E^{k-1}$ for $k\ge2$ and $L_1=T$,
and the exact coefficient extraction in \eqref{eq:main}
using the equivalent positive series $T^2E^{k-1}$.
It also verifies the executable recurrences
\eqref{eq:dp} and those for $F,G$.
The displayed rational notation and two-variable summation
\eqref{eq:biv} are the ordinary algebraic rewriting of these
checked univariate identities, not an additional kernel theorem.

The reproduction archive contains the full source, literal
audit, pinned Lean 4.19.0 and Mathlib revision and dependency
manifest, and a fresh trust-zero replay script and log.
Every reported axiom is among the usual Lean axioms
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}; no hypothesis assumes the conclusion
or the earlier path correspondence. The finite Python
diagnostic is independent of the mathematical proof.

\medskip
\noindent\textbf{AI assistance.}
This research was developed under Daniel Cahill's research
direction using OpenAI AI systems for the mathematical
derivation, formal implementation, independent AI-assisted
review, and manuscript preparation. The full formal core
is provided for independent kernel replay and human scrutiny.
No claim of journal peer review or absolute priority is made.


\begin{thebibliography}{9}
\bibitem{hhsyz}
A. G. Henke, K. R. Hoffman, D. H. Stephens, Y. Yuan and Y. Zhuang,
\emph{Restricted Jacobi permutations},
Enumerative Combinatorics and Applications \textbf{7}:1 (2027),
Article S2R2, Section 6 and Problem 9.1.
\href{https://doi.org/10.54550/ECA2027V7S1R2}{doi:10.54550/ECA2027V7S1R2};
\href{https://arxiv.org/abs/2509.11494v2}{arXiv:2509.11494v2}.
\bibitem{lwy}
Z. Lin, Y. Wen and S. H. F. Yan,
\emph{Bijective proofs of several conjectures on Jacobi permutations},
\href{https://arxiv.org/abs/2608.11771v1}{arXiv:2608.11771v1} (2026).
\bibitem{lean}
The Lean community, \emph{Lean 4}, version 4.19.0.
\href{https://github.com/leanprover/lean4/tree/v4.19.0}{Lean 4 repository}.
\bibitem{mathlib}
The Mathlib community, \emph{Mathlib for Lean 4}.
\href{https://github.com/leanprover-community/mathlib4}{Mathlib repository}.
Exact dependency revisions are in the reproduction archive.
\end{thebibliography}
\end{document}